\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\OO}{\mathcal O}
\newcommand{\Aff}{\mathbf A}
\newcommand{\PP}{\mathbf P}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Aut}{\underline{\operatorname{Aut}}}
\newcommand{\Isom}{\underline{\operatorname{Isom}}}
\newcommand{\FF}{\mathcal F}
\newcommand{\BB}{\mathcal B}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Natural quasi-coherent modules with bounded dilation weights have finite order over any base, after Cliff}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max\\ Claude Fable~5.2 (Anthropic) at effort max}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $S$ be any scheme and $d\ge1$. A natural quasi-coherent module on smooth schemes of relative dimension $d$ over $S$ whose dilation weights lie in $[a,b]$ has order at most $b-a+1$ on pointed germs: it is associated to a representation of the group of $(b-a+1)$-jets of coordinate changes. Modules of infinite rank are included, the bound holds after every base change, and it is attained by the augmentation modules of principal parts on curves. This extends Cliff's bound, proved for finite-dimensional representations over an algebraically closed field of characteristic zero, to arbitrary bases. At a fixed order $n$, natural bundles with affine finitely presented values that are $n$-local at pointed germs are equivalent to affine finitely presented $S$-schemes with an action of the group of augmented automorphisms of $\OO_S[t_1,\ldots,t_d]/(t_1,\ldots,t_d)^{n+1}$, and the same holds with values in any fibred category with effective Zariski descent; this answers the fixed-order question in unsigned notes of Grothendieck's archive. A formally local natural bundle with affine values of finite type has finite order locally on $S$.
\end{abstract}

\section{The coordinate-frame question}

How many coefficients of a local change of coordinates are visible to a functor on smooth schemes? Unsigned notes in the
Grothendieck archive, cote 23, scans 040--041, propose twisting an object
by the principal bundle of truncated coordinates and ask for the image
of that construction \citep{ArchiveNaturalBundles}. Their question concerns
a specified order; the leaves make no assertion that every cartesian
construction has some finite order. We answer the question at a fixed
order by a classification, for constructions with values in categories
admitting Zariski descent. We also prove that linear constructions with
bounded dilation weights have a finite order, with Cliff's bound: at most
the largest weight minus the smallest plus one, over any base scheme.

The fixed-order answer makes a classification problem concrete: a
construction on all smooth schemes can be recovered from one fibre and
one algebraic group action. Over a nonreduced parameter scheme, equality
on geometric points is insufficient for this purpose. The locality
condition below requires equality of morphisms over the entire parameter
scheme. A second issue is whether a finite order exists at all. For linear constructions we give a sharp weight bound; for more general affine values we establish a sufficient formal-extension criterion.

\subsection*{Conventions and locality}

Fix a scheme $S$ and an integer $d\geq0$. All schemes and morphisms
below are over $S$ when appropriate. For $n\geq0$, set
\[
 R_{d,n}=\OO_S[t_1,\ldots,t_d]/(t_1,\ldots,t_d)^{n+1},
 \qquad G_n=\Aut_{\mathrm{aug},\OO_S}(R_{d,n}).
\]
The augmentation sends every $t_i$ to zero; multiplication in $G_n$ is
composition of algebra automorphisms. Thus $G_n$ is trivial if $d=0$
or $n=0$. For a smooth morphism $X\to T$ of pure relative dimension $d$,
write $P^n_{X/T}$ for the augmented algebra of the $n$th infinitesimal
neighborhood of the diagonal, over $X$ by the first projection. It is
defined on affine charts by the diagonal ideal and glued under open
restriction. This definition applies to nonseparated $X/T$, as in
EGA IV, 16.3.1--16.3.2 and 16.3.7 \citep{EGAIVfour}.
The coordinate-frame bundle is
\begin{equation}\label{eq-frame-bundle}
 \FF_n(X/T)=\Isom_{\mathrm{aug},\OO_X}
       (R_{d,n}\otimes_{\OO_S}\OO_X,P^n_{X/T}).
\end{equation}
It has the right action $p\cdot g=p\circ g$.

A \emph{natural bundle} $\BB$ assigns an $X$-scheme $\BB_{X/T}$ to
every such $X/T$, with cartesian comparison isomorphisms for all
\'{e}tale $T$-maps in $X$ and all changes of base $T'\to T$.
They satisfy the identity, composition and interchange laws. A morphism
of natural bundles is a family of $X$-morphisms compatible with these
comparisons. Affineness and finiteness conditions will be stated
explicitly. For an \'{e}tale map $f:X\to Y$, our comparison direction is
\[
 c_f:f^*\BB_{Y/T}\xrightarrow{\ \sim\ }\BB_{X/T}.
\]

Call $\BB$ \emph{$n$-local at pointed germs} if the following holds
over every $T/S$. Let $x:T\to X$ and $y:T\to Y$ be sections. For two
\'{e}tale maps $f,g$ from a common open neighborhood of $x$ to $Y$,
with $fx=gx=y$, equality on the $n$th infinitesimal neighborhoods of
the sections implies equality
\[
 x^*c_f=x^*c_g:y^*\BB_{Y/T}\longrightarrow x^*\BB_{X/T}.
\]
This is equality of $T$-morphisms. The requirement includes every base
change, and restriction to a smaller common neighborhood is allowed.

\begin{maintheorem}[Classification at a fixed order]
\label{theorem-fixed-order-natural-bundles}
For every scheme $S$ and $d,n\geq0$, the assignment
\[
 (\xi,\rho:G_n\times_S\xi\to\xi)
 \longmapsto
 \bigl\{\FF_n(X/T)\times^{G_n}\xi_T\bigr\}_{X/T}
\]
is an equivalence between affine finitely presented $S$-schemes with
algebraic left $G_n$-action and $n$-local natural bundles with affine
finitely presented values. Equivariant maps correspond to natural
transformations. The associated bundle uses
$(pg,v)\sim(p,gv)$, and the inverse recovers
$\xi=0^*\BB_{\Aff^d_S/S}$.
For $n=0$ these bundles are precisely pullbacks of $S$-schemes.
For $d=0$ every natural bundle has order zero.
\end{maintheorem}

The categorical version identifies the exact descent requirement in
the archive's more general target. A category fibred in categories
$\Phi\to\mathrm{Sch}/S$ has \emph{effective Zariski descent} if objects
with isomorphism-valued descent data glue, and morphisms between them
glue uniquely. Coherent identifications of iterated pullbacks are
understood.

\begin{maintheorem}[The fibred-category formulation]
\label{theorem-categorical-natural-bundles}
Let $\Phi$ have effective Zariski descent for objects and morphisms.
Replace scheme values by cartesian assignments
$\BB_{X/T}\in\Phi(X)$ and interpret pointed $n$-locality as equality
of comparison morphisms in $\Phi(T)$. Then the same construction is
an equivalence between $G_n$-equivariant objects of $\Phi(S)$ and
$n$-local assignments. An action is an automorphism of the pullback
of an object over $G_n$, satisfying the identity and multiplication
laws. No finiteness or affineness assumption on these objects is needed.
\end{maintheorem}

For the finite-order question, put $G_\infty=\varprojlim_nG_n$.
A natural bundle is \emph{formally local} if it extends, compatibly
with base change, to the groupoids of pointed formal $d$-disks over
every $T/S$, with all continuous augmented isomorphisms. These disks
are Zariski locally isomorphic to
$\Spf\OO_T[[t_1,\ldots,t_d]]$. Its value on the formal completion of
$X\times_T X$ along the diagonal, considered over $X$, must be
$\BB_{X/T}$, with the specified naturality comparisons. This completion
is encoded by the inverse system of augmented principal-parts algebras. This is
additional data and a hypothesis, not a consequence of the definition
of a natural bundle.

\begin{maintheorem}[Finite order from algebraic formal locality]
\label{theorem-formal-locality-finite-order}
Let $\BB$ be formally local, with affine values of finite type over
their parameter bases. There is an open cover of $S$ on each member
of which $\BB$ is associated to a finite coordinate-frame bundle.
If $S$ is quasi-compact, one integer $n$ works over all of $S$ and
after every base change. The assertion also holds for finite locally
free module values with linear actions.
\end{maintheorem}

Finite presentation is therefore more than is needed for Theorem C.
The examples below show that arbitrary affine values may have
infinite order, and that even finitely presented values on a
non-quasi-compact base need not have a common order.

A natural quasi-coherent module assigns to each $X/T$ a quasi-coherent $\OO_X$-module, with linear comparison isomorphisms in the same directions and with the same compatibilities as above. Write $E=0^*\BB_{\Aff^d_S/S}$. Applying the comparison to the universal dilation $z\mapsto uz$ over $\mathbb G_{m,S}$ gives an algebraic action on $E$. Over each affine of $S$ its Laurent coaction is a grading $E=\bigoplus_i E_i$. Indeed the Laurent coefficient maps are mutually orthogonal projections by coassociativity, and the counit recovers each section as the finite sum of its components.

\begin{maintheorem}[Cliff's weight bound over a scheme]\label{theorem-natural-module-weight}
Let $S$ be any scheme and $d\ge1$. Suppose a natural quasi-coherent module has $E_i=0$ for $i\notin[a,b]$. Its order on pointed germs is at most $b-a+1$. It is the module associated to a representation of $G_{b-a+1}$ on $E$. Both assertions hold after arbitrary change of base. If $E$ is of finite type, such a bound exists locally on $S$, and one order works globally if $S$ is quasi-compact. If $E$ is finite locally free, one global order also exists whenever $S$ has finitely many connected components, with no quasi-compactness assumption. For each $m\ge1$ there is a natural vector bundle on relative curves of exact order $m$ with weights $1,\ldots,m$.
\end{maintheorem}

The vanishing assumption concerns the graded module on the base scheme, including its nilpotents. It requires neither flatness nor finite generation. For example one can take arbitrary direct sums of finite-order representations whose dilation weights stay in a common finite interval. The order concerns scheme-valued families of germs and thus also controls their infinitesimal variation.

\subsection*{Credit and context}

The archive supplies the coordinate-frame construction and its
fixed-order essential-image question. Scan 040 already gives principal
parts as augmented algebras; the augmentation must also be specified
in the automorphism group. The reconstruction on scan 041 is cancelled.
The leaves allow a full fibred subcategory of smooth schemes, usually
the whole category. Our theorems concern the whole category used in
the definitions, which contains affine space, translations and all
relative coordinate charts. The working hand of these unsigned
leaves is not identified.

\begin{remark}[The classical smooth comparison]
\label{remark-smooth-natural-bundle-comparison}
For smooth manifolds of fixed dimension, natural bundles with
finite-dimensional smooth fibres satisfy locality on open sets and
smooth regularity in parameter families. At a fixed finite order they
correspond to smooth actions of the corresponding jet group, and
natural transformations correspond to equivariant maps
\citep[\S\S14.1--14.6 and Theorem 14.12, pp.~138--143]{KMS1993}.
The vector-bundle case is \S14.8. The same source attributes the
automatic finite-order theory to Palais--Terng and Epstein--Thurston
\citep{PalaisTerng1977,EpsteinThurston1979}. An algebraic treatment over
smooth real or complex manifolds is due to \citet[\S1]{KatsyloTimashev2008}:
there a natural bundle is by definition associated to the coframe bundle of
some finite order, whose group is the automorphism group of a truncated
polynomial algebra, and the subject is the classification of the algebraic
natural operations between such bundles, not the recognition of the bundles
themselves.
These smooth statements use a different category and do not assert
formal locality or finite order for arbitrary scheme-valued
assignments. Theorems A--B give the algebraic fixed-order formulation;
Theorem C has the explicit additional formal-locality hypothesis.
\end{remark}

Navarro, Navarro and Tejero Prieto give the holomorphic fixed-order
classification in Theorem 1.6 and its equivalence with the functorial
formulation in Proposition 1.11 \citep{NavarroNavarroTejero2018}.
Their holomorphic regularity condition controls parameter families.
The corresponding role here is played by algebraic comparisons over
every parameter scheme, including nonreduced ones. Their classification
and the smooth one are known inputs for comparison, not statements
reproved in this paper.

For algebraic modules the closest antecedent is \citet[Theorem 5.2.1, Step 1, and Proposition 7.2.5]{Cliff2017}. Her representation of the pointed \'etale germ group factors through a finite jet group, and her proof explicitly gives the largest dilation weight minus the smallest plus one. It uses the positive grading of the coefficients of polynomial changes of coordinates and an extension from \'etale germs. Her ground field is algebraically closed of characteristic zero. The numerical bound is hers. Theorem~\ref{theorem-natural-module-weight} proves it on arbitrary bases by comparing actual charts after scaling, for quasi-coherent modules with bounded weights. It tests all parameter rings, including rings in positive and mixed characteristic.

There is a proof detail in the cited arXiv version that deserves separation from the weight estimate. Step~2 of its Theorem~5.2.1 invokes Lemma~5.1.3 to pass from polynomial changes of coordinates to all \'etale germs. That lemma proves injectivity of restriction for functions already defined on the formal-coordinate group. Identifying their extensions with the original matrix coefficients on the \'etale-germ subgroup requires a further argument. The contraction of two charts below makes this comparison directly, while preserving Cliff's estimate and the attribution of her finite-order theorem.

Formal-coordinate torsors and associated vector bundles are classical
in algebraic geometry as well. Frenkel constructs them on smooth
complex curves in \S4.2 and discusses their higher-dimensional version
in \S6.1 \citep{Frenkel2001}. That construction is the relevant
formal-geometric context; it does not supply the arbitrary-base
equivalence for the general targets of Theorem B. The proof below
uses the known \'{e}tale-coordinate, principal-parts and affine-descent
theorems at their exact scope \citep[Tags 054L, 0H8Z, 0H90, 0H93,
023E and 0245]{Stacks}. It spells out the parameter-dependent
comparison and the coefficient argument needed for these formulations.

\section{Proof overview}

The central difficulty in recovering the group action is to obtain an
algebraic morphism, with its laws over every base, from a rule on smooth
schemes. Translation by the universal point trivializes the value on
affine space as a whole scheme. A universal truncated coordinate
change is a polynomial map that is \'{e}tale near the zero section.
Applying the natural bundle there gives the action. Pointed locality
identifies different representatives and proves the group law over
$G_n\times_SG_n$.

An \'{e}tale chart need not have an inverse on a Zariski neighborhood.
On overlaps we instead center both coordinate systems at their universal
point and compare two maps on the same pointed neighborhood. Their jets
agree, so locality gives the required equality. Effective descent then
glues the fibre models. The same steps use only pullbacks and descent,
which explains Theorem B and the necessity of its target hypothesis.

Formal locality supplies an action of $G_\infty$. For an affine fibre
of finite type, the images of finitely many algebra generators involve
only finitely many coordinate coefficients. The coefficient-ring
inclusions are faithfully flat, so every relation and every action
identity already holds at that finite stage. Quasi-compactness is used
only to choose one bound from a finite cover of the base.

For a natural module, shrinking the two charts toward the origin produces a family over the affine line. Equality of their $n$-jets makes their difference divisible by $t^n$ after contraction, where $t$ is the parameter. On the punctured line the difference of their actions has Laurent exponents at most the weight spread. Taking $n$ larger than that spread forces the two actions to agree. This calculation tests nilpotent parameters directly.

\section{Coordinate groups and principal parts}

We first identify the group and its torsor, keeping the low-order cases
separate from the invertible-linear-term construction.

\begin{lemma}[The truncated coordinate group and its frames]
\label{lemma-truncated-coordinate-frames}
If $d,n\geq1$, the group scheme $G_n$ is affine and finitely presented;
its underlying scheme is
\[
 \GL_{d,S}\times_S\Aff_S^{q_{d,n}},\qquad
 q_{d,n}=d\left(\binom{d+n}{n}-1-d\right).
\]
For $m\geq n\geq1$, truncation $G_m\to G_n$ is faithfully flat,
and as a morphism of schemes it is a projection with affine-space
factor. The map $G_m\to G_0$ is faithfully flat too; when $d,m>0$
its fibre is $\GL_d$ times an affine space.
For smooth $X/T$ of pure relative dimension $d$, \eqref{eq-frame-bundle}
is a Zariski locally trivial right $G_n$-torsor. It commutes with
arbitrary base change in $T$ and with \'{e}tale maps in $X$.
\end{lemma}
\begin{proof}
An augmented endomorphism of $R_{d,n}$ is specified by $d$ polynomials
of degree at most $n$ with zero constant terms. It is invertible exactly
when its linear coefficient matrix is invertible. Necessity follows
on the augmentation ideal modulo its square. For sufficiency, invert
the linear matrix and then solve successively for the homogeneous
terms of the inverse in degrees $2,\ldots,n$; at each step the already
known lower terms leave a linear equation with that invertible matrix.
No integer is divided out. Substitution and truncation give the group
law, and this recursion gives its inverse morphism. Counting monomials
gives $q_{d,n}$.

Truncation above level one forgets only higher coefficient variables.
Its coordinate-ring map is a polynomial extension, hence faithfully
flat. At level zero the target is $S$ and the source is the displayed
product with $\GL_d$; it is flat and has the identity section, hence
is faithfully flat. If $d=0$ or $n=0$, both the algebra and group have
the stated trivial form.

Smooth morphisms admit Zariski open charts with an \'{e}tale map
$u:U\to\Aff^d_V$, where $V$ is open in $T$
\citep[Tag 054L]{Stacks}. The principal-parts diagonal description,
arbitrary base-change formula and formally \'{e}tale invariance
\citep[Tags 0H90, 0H8Z and 0H93]{Stacks} identify $P^n_{U/V}$ with
the truncated polynomial algebra on the differences
$u_i(\text{second point})-u_i(\text{first point})$.
Here the common coefficient ring in Tag 0H93 is $R$ throughout.
These are augmented isomorphisms, hence local sections of the frame
torsor. Two such frames differ uniquely by source composition with
$G_n$, which proves the torsor assertion.

The cited maps are functorial, so their base-change and \'{e}tale
identifications respect overlaps. In particular, the same argument
glues the affine-chart definitions of $P^n$ under open restriction.
It does not require the diagonal to be closed in all of $X\times_T X$,
nor $X/T$ to be separated. The universal isomorphism sheaf is
represented by the locally trivial affine torsor obtained from these
transition maps. This proves all the claimed compatibilities.
\end{proof}

\begin{lemma}[The normal-neighborhood transition]
\label{lemma-normal-neighborhood-transition}
For a sheaf of rings $C$ with ideal $I$ and $0\leq n\leq m$, the
kernel of $C/I^{m+1}\to C/I^{n+1}$ is
\[
 I^{n+1}/I^{m+1}=\bigl(I/I^{m+1}\bigr)^{n+1}
 \quad\hbox{in }C/I^{m+1}.
\]
This corrects the transition paragraph following EGA IV, 16.1.2,
printed p.~6 \citep{EGAIVfour}.
\end{lemma}
\begin{proof}
The inverse image of zero is $I^{n+1}$, modulo the source's quotient
ideal $I^{m+1}$. Multiplication in the quotient identifies this ideal
with the displayed power of the source augmentation ideal. The printed
expression instead takes the $m$th power of $I/I^{n+1}$ and refers
to the target ring. For $C=k[t]$, $I=(t)$ and $n=m=1$, the transition
is the identity of $k[t]/(t^2)$, so its kernel is zero; the printed
first power is nonzero. The corrected square is zero, as required.
\end{proof}

\section{Recovering the action and the bundle}

We now prove the fixed-order equivalence, including its action
convention and its statement about morphisms.

\begin{proof}[Proof of Theorem A]
Given a left $G_n$-scheme $\xi$, trivialize the right torsor $\FF_n$
on coordinate charts. Its transition maps act on $\xi$, and the
torsor cocycle gives descent data on the schemes $U\times_S\xi$.
Affine descent is effective \citep[Tag 0245]{Stacks}; affineness and
finite presentation are local on the target for these Zariski charts.
The gluing produces the associated bundle. The compatibilities in
Lemma~\ref{lemma-truncated-coordinate-frames} make it natural.
On a fibre at a section its comparison depends only on the induced
map on the truncated algebra, so it is $n$-local.

Conversely, let $\BB$ be $n$-local and put
$\xi=0^*\BB_{\Aff^d_S/S}$. Translation gives a canonical isomorphism
\begin{equation}\label{eq-translation-trivialization}
 \BB_{\Aff^d_S/S}\simeq\Aff^d_S\times_S\xi.
\end{equation}
To see that this is an isomorphism over the whole affine space, use
the parameter scheme $T=\Aff^d_S$, with universal point $a$, and the
automorphism $z\mapsto z+a$ of $\Aff^d_T$. Pulling its cartesian
comparison back to the zero section identifies the fibre at $a$
with the fibre at zero. Base-change compatibility identifies these
with the two sides of \eqref{eq-translation-trivialization}; translation
by $-a$ supplies the inverse. The construction is compatible with
all further base changes.

Assume first $d,n\geq1$. Over $G_n$, represent its universal element
$g$ by polynomials $P_g$ of degrees at most $n$, with zero constant
terms. The map $P_g:\Aff^d_{G_n}\to\Aff^d_{G_n}$ is \'{e}tale on
the open set where its Jacobian determinant is invertible; that set
contains the zero section. The restricted comparison $c_{P_g}$ at
zero, and \eqref{eq-translation-trivialization}, give a morphism
\[
 \rho:G_n\times_S\xi\longrightarrow\xi.
\]
If another polynomial or \'{e}tale representative has the same
$n$-jet, $n$-locality makes the two maps equal. This equality holds
over the parameter scheme, not just at its geometric points.

For clarity about multiplication, write $gh=g\circ h$ as algebra
automorphisms. On geometric maps, $P_{gh}$ has the same $n$-jet as
$P_h\circ P_g$. The cartesian composition law reads
$c_{P_h\circ P_g}=c_{P_g}\circ P_g^*c_{P_h}$. Apply $n$-locality
over $G_n\times_SG_n$ on the common open neighborhood of zero
where the compositions are \'{e}tale. Pullback to zero gives
\[
 \rho(gh,-)=\rho(g,-)\circ\rho(h,-).
\]
The identity representative gives the identity map. Thus $\rho$ is
an algebraic left action with precisely the convention in the theorem.

For a relative coordinate chart $u:U\to\Aff^d_T$, the comparison
$c_u$ and \eqref{eq-translation-trivialization} give
\[
 \theta_u:U\times_S\xi\xrightarrow{\ \sim\ }\BB_{U/T}.
\]
We check its transition as a morphism over an overlap $W$ of two
charts $u,v$. Make $W$ the parameter base and center both coordinate
maps at its universal point. They give frames $p_u,p_v$ of
$P^n$ over $W$. Write $p_v=p_u g$ for their unique transition
$g:W\to G_n$. The maps $v$ and $P_g\circ u$, after centering,
have the same $n$-jet at the diagonal section. Both are \'{e}tale
on a common open neighborhood of that section. Locality therefore
gives the transition below. The comparison for each centered chart,
pulled back to the diagonal section, is exactly $\theta_u$ or
$\theta_v$: centering composes the chart with translation by the
negative universal point, and the translation trivialization was
defined by that same comparison. Thus
\begin{equation}\label{eq-overlap-transition}
 \theta_v=\theta_u\circ\rho(g,-)
 \quad\hbox{over }W.
\end{equation}
There is no use of a Zariski inverse to an \'{e}tale chart.
Equation~\eqref{eq-overlap-transition} is exactly the relation
$(p_u g,v_0)\sim(p_u,g v_0)$ for the associated bundle. The local
isomorphisms glue and respect all naturality comparisons, because
the same argument applies after every base change and \'{e}tale map.

For $n=0$, the translation trivialization still exists. Every pair
of centered pointed maps has the same zeroth neighborhood, namely
the parameter scheme itself. Zero-locality makes every centered
overlap transition the identity. Hence the local pullbacks of
$\xi$ glue to $X\times_S\xi$. No polynomial representative of
a zero-jet is needed. For $d=0$, the smooth structure map $X\to T$
is \'{e}tale. Naturality gives
$\BB_{X/T}\simeq X\times_T\BB_{T/T}$, and base change from
$S/S$ identifies the latter with $X\times_S\BB_{S/S}$.

Finally, a natural transformation restricts at zero to a map between
the fibres $\xi$. Naturality for the universal polynomial coordinate
change makes it equivariant. Conversely, an equivariant map gives
compatible maps on all associated bundles. Translations determine
the transformation on affine space from its zero fibre, and coordinate
charts then determine it everywhere. These operations are mutually
inverse on morphisms. They also identify the recovered action of an
associated bundle with its original action, proving the equivalence.
\end{proof}

\begin{proof}[Proof of Theorem B]
Choose coordinate charts and use the action on $\xi\in\Phi(S)$
to turn the frame transitions into isomorphisms of its pullbacks.
Their cocycle law is the action law. Effective descent gives an
object of $\Phi(X)$, and descent for morphisms makes the construction
independent, up to a unique compatible isomorphism, of the chart
cover. It is compatible with the required pullbacks.

Conversely, the translation comparison, universal polynomial
representative and centered-overlap comparison in the preceding
proof use only pullbacks, cartesian isomorphisms and equalities of
morphisms. They therefore give a universal automorphism over $G_n$
with its action laws in $\Phi$. Pointed locality gives the same
overlap equality \eqref{eq-overlap-transition}. Effective descent
identifies the given object with the associated object. Restriction
at zero and equivariant gluing are inverse on morphisms by the same
translation and chart comparisons. The zero cases use only these
comparisons as well. No finiteness property of $\xi$ enters the argument.
\end{proof}

\section{Why formal locality can force finite order}

The remaining assertion is a coefficient calculation for a particular
inverse system of affine groups.

\begin{lemma}[Finite coefficient stage]
\label{lemma-finite-coordinate-action-stage}
Let $S$ be any scheme, and let $\xi$ be an affine $S$-scheme of finite
type with an algebraic $G_\infty$-action. Zariski locally on $S$ the
action factors through some $G_n$. If $S$ is quasi-compact, one $n$
works globally. The same holds for linear actions on finite locally
free modules.
\end{lemma}
\begin{proof}
The case $d=0$ is immediate. Suppose $d>0$ and work over
$V=\Spec A\subset S$, with $\xi_V=\Spec B$ and
$G_{n,V}=\Spec H_n$. For $n\geq1$, Lemma~\ref{lemma-truncated-coordinate-frames}
identifies the transitions with polynomial extensions in the higher
coefficients. In particular,
\[
 H_\infty=\varinjlim_nH_n,
 \qquad H_n\longrightarrow H_\infty
\]
is faithfully flat, as is the corresponding inclusion with two
copies of the coefficient rings. The left action is a left coaction
\[
 \delta:B\longrightarrow H_\infty\otimes_AB.
\]
Choose finitely many $A$-algebra generators of $B$. Their images lie
in $H_n\otimes_AB$ for some $n\geq1$. Because
$H_n\otimes_AB\to H_\infty\otimes_AB$ is injective, every
relation between those generators already vanishes at level $n$.
Thus the chosen images define an $A$-algebra map
$\delta_n:B\to H_n\otimes_AB$. This argument applies to all
relations individually; finite presentation of $B$ is unnecessary.

The counit identity follows by applying the counit at the finite
stage. The two sides of coassociativity become equal in
$H_\infty\otimes_AH_\infty\otimes_AB$; injectivity of
\[
 H_n\otimes_AH_n\otimes_AB
 \longrightarrow H_\infty\otimes_AH_\infty\otimes_AB
\]
makes them equal already at level $n$. Since each $H_n$ is a Hopf
subalgebra of $H_\infty$, these are exactly the action identities
for $G_n$.

For quasi-compact $S$, choose finitely many affine opens and take
the maximum of their bounds. On any intersection the resulting
$G_n$-actions become the given action after pullback along the
faithfully flat affine morphism $G_\infty\to G_n$. Equality of
morphisms is detected by this cover, so the local actions agree
and glue. This argument does not require the intersections to be
quasi-compact. For a finite locally free module, trivialize it on
the affine cover and apply the same argument to the finitely many
entries of its coaction matrix; the linear action identities descend
by the same injections.
\end{proof}

\begin{proof}[Proof of Theorem C]
Let $\xi$ be the value of the formal-disk functor on the standard
disk over $S$. Base-change compatibility identifies its value on
the standard disk over $T$ with $\xi_T$. Apply the functor to the
universal formal coordinate change over $G_\infty$. It gives an
algebraic action on $\xi$; compatibility with composition gives
the action laws over $G_\infty\times_SG_\infty$.

Trivialize any formal disk on a Zariski cover of its parameter base.
On overlaps its coordinate changes are elements of $G_\infty$,
so functoriality identifies its value with the object obtained by
twisting $\xi$ with the formal-coordinate torsor. Affine descent
is effective. In particular this applies to the completed diagonal
disk of $X/T$, whose value is $\BB_{X/T}$ by formal locality.

Lemma~\ref{lemma-finite-coordinate-action-stage} factors the action
through $G_n$ locally on $S$, or globally for quasi-compact $S$.
Transition functions for the formal-coordinate torsor then act
only through their truncations. The same descent data therefore
give $\FF_n(X/T)\times^{G_n}\xi_T$. This proves the assertion,
including compatibility with every later base change. The module
case uses the last clause of the lemma and descent for modules
\citep[Tag 023E]{Stacks}.
\end{proof}

\section{Contracting two charts}

We prove Theorem~\ref{theorem-natural-module-weight} by retaining the parameter of the contraction even over its infinitesimal thickenings. The proof is Zariski local on a parameter scheme $T$; take it affine. Let two \'etale maps from a neighborhood of a section $x:T\to U$ to a smooth $Y/T$ have the same $n$-jet and common value $y$. Composing them with one \'etale chart of $Y/T$ centered at $y$ reduces equality of the comparisons to the case $Y=\Aff^d_T$ and $y=0$, by invertibility and composition of comparisons. Write the resulting two charts as $f,g$.

Choose a further centered \'etale chart $p:U\to\Aff^d_T$ near $x$; one may use $f$. After shrinking around the section, its ideal $I$ is generated by the coordinates of $p$. Indeed $p^{-1}(0)\to T$ is \'etale and its section is open; on affine neighborhoods the section is closed, so the other part of this fibre can be removed. Everything in the argument can be done locally on $T$. Denote by $D$ the pullback of this chart by
\[
   \Aff^d_{T[t]}\longrightarrow\Aff^d_T,\qquad (t,z)\longmapsto tz ,
\]
where $T[t]=T\times\Aff^1$. Write $p':D\to\Aff^d_{T[t]}$ for its \'etale projection and $h:D\to U$ for the other map. There is a section $x'$ over $T[t]$ given by $x$ and $z=0$. In these coordinates $h^*I\subseteq(t)$ and multiplication by $t$ is injective on $\OO_D$ by flatness over the polynomial chart. Consequently the coordinate functions $f\circ h$ and $g\circ h$ are divisible by $t$, defining two maps
\[
    f'=(f\circ h)/t,\qquad g'=(g\circ h)/t
         :D\longrightarrow\Aff^d_{T[t]} .
\]
They are \'etale near $x'$: away from $t=0$ they are the original charts in scaled coordinates, and at $t=0$ their relative linear parts are $df\,(dp)^{-1}$ and $dg\,(dp)^{-1}$. For the latter assertion, write the coordinates of $f$ and $g$ as linear combinations of the coordinates of $p$ and restrict the coefficients to $x$. The Jacobian criterion for a map between smooth schemes of equal relative dimension applies at each point of the section. Restrict to the common \'etale locus. Equality of $n$-jets means $f-g\in I^{n+1}$ coordinate by coordinate on a neighborhood of $x$; hence $f'-g'\in(t^n)$ there.

For any of these charts let $C_f$ be the origin-fibre map of $c_f$, from $E_T$ to $x^*\BB_{U/T}$. Put $A_f=C_p^{-1}C_f$, an endomorphism of $E_T$. Use $p',f',g'$ in the same definition to obtain $A_{f'}(t),A_{g'}(t)$ over $T[t]$. Modulo $t^n$ the two maps of schemes $f',g'$ coincide. Compatibility of comparisons with base change implies that the two endomorphisms agree over $T[t]/(t^n)$. On inverting $t$, $p'=\delta_{1/t}\circ p\circ h$ and $f'=\delta_{1/t}\circ f\circ h$, where $h$ identifies the generic family with the pullback of $U$. The composition law gives
\[
   A_{f'}(t)=C_{\delta_{1/t}}^{-1} A_f C_{\delta_{1/t}} ,
\]
and the identical formula for $g$. Thus the component of their difference from weight $i$ to weight $j$, applied to any section $v\in E_i(T)$, is $t^{j-i}$ times the corresponding component of $(A_f-A_g)v$. On the other hand it belongs to $t^n E_j(T)[t]$. In the Laurent polynomial module each coefficient is unique even if $E_j(T)$ has torsion or infinite rank. Since $j-i\le b-a<n$ for $n=b-a+1$, the component vanishes. All weight components vanish, hence $C_f=C_g$. This proves pointed locality. Apply Theorem~\ref{theorem-categorical-natural-bundles} to the category of quasi-coherent modules, using Zariski descent, to obtain the representation assertion. A finite generating set on an affine open has only finitely many homogeneous components, which also generate. The weights are thus bounded on each such open and on any finite union of them.

For the additional global assertion, each $E_i$ is a direct summand of the finite locally free module $E$, hence finite locally free, and its rank is locally constant. On a connected component its nonzero rank is detected at any one point. Only finitely many weights occur at that point, so exactly those weights occur on the entire component. Finitely many connected components therefore give a finite global set of weights. Its minimum and maximum yield the required order; the zero module has order zero.

For sharpness on relative curves take the augmentation ideal of the algebra of principal parts of order $m$. In a coordinate its basis is $z,\ldots,z^m$ and dilation acts on $z^i$ with weight $i$. For $m\ge2$ the pointed map $z\mapsto z+z^m$ is \'etale at zero and has the same $(m-1)$-jet as the identity, but takes $z$ to $z+z^m$ on this module. For $m=1$ the universal dilation already distinguishes two identical zero-jets. The construction works over any nonempty base. This finishes the proof.
 
\begin{corollary}[Affine values with an upper weight bound]\label{corollary-natural-affine-weights}
Let $\BB$ have affine values and give its quasi-coherent coordinate algebras the linear comparison obtained by taking the inverse of the comorphism of each cartesian isomorphism. Suppose that over the base, the origin coordinate algebra has no dilation weights above $b$, where $a\le b$, and is generated as an algebra by homogeneous sections of weights at least $a$, locally on $S$. Then the scheme-valued assignment has order at most $b-a+1$ (for a zero algebra take order zero).
\end{corollary}
\begin{proof}
Apply the scaled-chart comparison in the proof of Theorem~\ref{theorem-natural-module-weight} to one homogeneous algebra generator of weight $i\ge a$. Every component of the image has weight $j\le b$, hence $j-i\le b-a$. Its difference is also divisible by $t^{b-a+1}$, so it vanishes. The comparison maps are algebra maps and agree on a generating family; hence they agree on the whole algebra. Taking relative spectra gives the assertion. Lower weights of arbitrary products need not have any uniform bound.
\end{proof}

\section{The hypotheses in small examples}

Four examples distinguish the marked point, descent, finite type and
the existence of a single bound on the base.

\begin{example}[Unaugmented dual-number automorphisms]
\label{example-unaugmented-jet-actions}
Over $k=\mathbf F_2$, let $H$ be the unaugmented automorphism group
of $k[t]/(t^2)$. In geometric composition notation,
\[
 H(A)=\{v\mapsto av+b:a\in A^\times,\ b^2=0\}
\]
for every $k$-algebra $A$. Its marked-point subgroup is
$G=\mathbf G_m$. The two $H$-actions on $\Aff^1_k$ given by
$v\mapsto av+b$ and $v\mapsto av$ have equal restrictions to
$G$, but are not equivariantly isomorphic. Thus replacing augmented
frames and actions by unaugmented ones does not give the equivalence
of Theorem A.
\end{example}
\begin{proof}
An $A$-algebra endomorphism sends $t$ to $b+at$. The image $b+at$
has square zero exactly when $b^2=0$, and the endomorphism is invertible
exactly when $a$ is a unit.
Both displayed actions satisfy the affine-group composition law.
The subgroup $a=1$ is $\alpha_2$, the kernel of Frobenius on the
additive group. It acts trivially in the second action and
nontrivially in the first. For example, over
$A=k[\epsilon]/(\epsilon^2)$, translation by $\epsilon$ takes zero
to $\epsilon$. An equivariant isomorphism would conjugate a
nontrivial action into a trivial one, which is impossible.

To compare with algebra frames, give $H$ the algebra-composition
law and use the left actions
\[
 v\longmapsto a^{-1}(v-b),\qquad v\longmapsto a^{-1}v.
\]
Their restrictions to the augmented algebra group are again equal,
and their $\alpha_2$ actions still differ. In these conventions the
unaugmented frame torsor is obtained from the augmented one by
extension of structure group $G\to H$. Locally both are the
corresponding groups, so the associated object for an $H$-action
is the associated object for its restricted $G$-action. The two
nonisomorphic actions therefore give isomorphic natural bundles.
This detects nilpotent translations that geometric points alone
would miss.
\end{proof}

\begin{example}[A fibred target without effective descent]
\label{example-ineffective-natural-bundle-descent}
Over $S=\Spec\mathbf Q$, let $\Phi(T)$ be the full category of
$T$-schemes isomorphic to $\Aff^1_T$, with the usual pullbacks.
This is a fibred category, but the coordinate-frame construction
need not take values in it.
\end{example}
\begin{proof}
Take $d=n=1$. A frame sends $t$ to a basis of the cotangent line;
the left weight-one action of $G_1=\mathbf G_m$ therefore associates
to it the total space of $\Omega^1_{X/S}$. On $X=\PP^1_{\mathbf Q}$
this line is $\OO_X(-2)$, by the Euler sequence
\citep[Tag 0FMH]{Stacks}. Its total space is not $X$-isomorphic
to $\Aff^1_X$. Indeed, an isomorphism would send its zero section
to a section of the trivial affine line. Every such section has
trivial normal bundle, by translating it to zero. The normal bundle
of the zero section of the total space of a line bundle is that
line bundle, whereas $\OO_X(-2)$ is not trivial. The latter also
follows from $H^0(X,\OO_X(-2))=0$ and
$H^0(X,\OO_X)=\mathbf Q$ \citep[Tag 01XT]{Stacks}.
Thus the local objects glue as schemes but leave the chosen target.
\end{proof}

\begin{example}[An affine natural bundle of infinite order]
\label{example-infinite-formal-frame-bundle}
For relative dimension one over $\mathbf Q$, the full formal-frame
bundle $\FF_\infty(X/T)=\varprojlim_n\FF_n(X/T)$ is affine and
formally local, but has no finite order. Its fibre is not of finite type.
\end{example}
\begin{proof}
On an \'{e}tale coordinate chart, compatible frames at all orders
are represented by
\[
 \Spec\OO_U[a_1,a_1^{-1},a_2,a_3,\ldots].
\]
The coordinate changes glue these affine schemes, and the finite
principal-parts compatibilities give arbitrary base change and
\'{e}tale naturality. A pointed formal disk has the same frame
construction, so it defines the required formal extension. The
polynomial algebra with all these independent coefficients is not
finitely generated over the ground field.

For each $n\geq1$, the map $t\mapsto t+t^{n+1}$ is \'{e}tale
on an open neighborhood of zero and has the identity $n$-jet.
It changes the $(n+1)$st coefficient of the standard formal frame,
so it acts nontrivially on the fibre of $\FF_\infty$. Consequently
the natural bundle is not $n$-local. For $n=0$, the map $t\mapsto2t$
already changes the first coefficient while fixing the zeroth jet.
This proves failure at every finite order without a rational-point
enumeration or a claim about arbitrary unmarked formal automorphisms.
\end{proof}

\begin{example}[No common order on a non-quasi-compact base]
\label{example-unbounded-jet-orders}
Fix relative dimension one and let $S=\coprod_{m\geq1}\Spec\mathbf Q$. On component $m$, assign
the order-$m$ frame bundle. These assignments form a formally local
natural bundle with affine finitely presented values, but no single
order works on all of $S$.
\end{example}
\begin{proof}
Every $T/S$ and every $X/T$ split into their open-and-closed component
pieces. Assign $\FF_m$ on the piece above component $m$ and take
their disjoint union. This is an affine morphism locally of finite
presentation, since both properties hold on the open cover by those
pieces. An affine morphism is quasi-compact and quasi-separated,
so it is finitely presented. Truncating the formal-coordinate
torsor to order $m$ gives the compatible formal-disk extension.

Given $n\geq1$, choose a component $m>n$. The same map
$t\mapsto t+t^{n+1}$ has identity $n$-jet but acts nontrivially
on its order-$m$ frames. For $n=0$, use $t\mapsto2t$ on any
component. Thus no common bound exists, despite finite presentation
of every assigned morphism.
\end{proof}

\section{Scope of the answer}

Theorems A--B answer the fixed-order essential-image question for
the full smooth category, with augmented coordinate groups,
parameter-wise pointed locality and effective Zariski descent.
They do not claim the same result for an arbitrary chosen
subcategory that omits affine space or the coordinate comparisons.
The descent counterexample explains why an unqualified fibred
target is insufficient. The augmentation example states the
consequence of removing the marked point; it does not resolve
the cancelled notation on the archival leaf.

Theorem C proves finite order under formal locality and finite type,
with quasi-compactness supplying the global bound. Theorem~\ref{theorem-natural-module-weight} removes the formal-extension requirement for modules of bounded dilation weights. For a general finite-type affine scheme-valued natural bundle, its coordinate algebra can have arbitrarily large weights. The contraction no longer bounds the degrees seen by that algebra. Automatic finite order in this generality is left open here. The infinite-frame example explains the role of finite type and the disjoint-union example exhibits failure of a single bound over a non-quasi-compact base.

\subsection*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the paper in November and December 2026; separate instances of the same model reconstructed the four main theorems from their statements and checked every proof. Claude Opus~5.5 (Anthropic) at effort max added the comparison with Palais--Terng, Epstein--Thurston and Katsylo--Timashev and read the whole paper; Claude Fable~5.2 (Anthropic) at effort max rewrote the opening of Section~1. The finite calculations, which test truncated substitutions and the sharpness example with nilpotent scalars, are programs in the \href{\workbenchurl}{workbench}; the \href{\recordurl}{records page} indexes the statements. No human has checked this paper, and none of it is formalized. The text is dedicated to the public domain under CC0~1.0.

\begingroup
\small
\setlength{\bibsep}{1.5pt}
\hyphenpenalty=10000\exhyphenpenalty=10000

\endgroup

\begin{thebibliography}{6}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Cliff(2017)]{Cliff2017}
Emily Cliff, Universal D-modules and stacks of \'etale germs of $n$-dimensional varieties, arXiv:1410.8457v3 (2017), especially Theorem 5.2.1 and Proposition 7.2.5. \url{https://arxiv.org/abs/1410.8457}.
\bibitem[Epstein and Thurston(1979)]{EpsteinThurston1979}
D.~B.~A. Epstein and W.~P. Thurston.
\newblock Transformation groups and natural bundles.
\newblock \emph{Proceedings of the London Mathematical Society (3)},
  38\penalty0 (2):\penalty0 219--236, 1979.
\newblock \doi{10.1112/plms/s3-38.2.219}.

\bibitem[Frenkel(2001)]{Frenkel2001}
Edward Frenkel.
\newblock Vertex algebras and algebraic curves.
\newblock arXiv:math/0007054v4; S{\'e}minaire Bourbaki, expos{\'e} 875, 2001.
\newblock URL \url{https://arxiv.org/abs/math/0007054v4}.
\newblock Version of 7 September; published in Ast{\'e}risque 276 (2002), pp.
  299--339.

\bibitem[Grothendieck and Dieudonn{\'e}(1967)]{EGAIVfour}
Alexander Grothendieck and Jean Dieudonn{\'e}.
\newblock {\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique. {IV}: {\'E}tude
  locale des sch{\'e}mas et des morphismes de sch{\'e}mas, quatri{\`e}me
  partie.
\newblock \emph{Publications Math{\'e}matiques de l'IH{\'E}S}, 32:\penalty0
  5--361, 1967.
\newblock \doi{10.1007/BF02732123}.
\newblock URL \url{https://www.numdam.org/item/PMIHES_1967__32__5_0/}.

\bibitem[Katsylo and Timashev(2008)]{KatsyloTimashev2008}
P.~I. Katsylo and D.~A. Timashev.
\newblock Natural differential operations on manifolds: an algebraic approach.
\newblock \emph{Sbornik: Mathematics}, 199\penalty0 (10):\penalty0 1481--1503,
  2008.
\newblock \doi{10.1070/SM2008v199n10ABEH003969}.
\newblock Read in the version arXiv:math/0607074 (2006).

\bibitem[Kol{\'a}{\v r} et~al.(1993)Kol{\'a}{\v r}, Michor, and
  Slov{\'a}k]{KMS1993}
Ivan Kol{\'a}{\v r}, Peter~W. Michor, and Jan Slov{\'a}k.
\newblock \emph{Natural Operations in Differential Geometry}.
\newblock Springer, 1993.
\newblock \doi{10.1007/978-3-662-02950-3}.
\newblock URL \url{https://www.mat.univie.ac.at/~michor/kmsbookh.pdf}.
\newblock Corrected electronic version hosted by the author.

\bibitem[{Montpellier Grothendieck Archive}(n.d.)]{ArchiveNaturalBundles}
{Montpellier Grothendieck Archive}.
\newblock Notes on differential functors of finite order.
\newblock Montpellier mathematical archive, cote 23, n.d.
\newblock URL \url{https://grothendieck.umontpellier.fr/23.pdf}.
\newblock Unsigned leaves, working hand unconfirmed; scans 040--041; manuscript
  footer pages 39--40.

\bibitem[Navarro et~al.(2018)Navarro, Navarro, and {Tejero
  Prieto}]{NavarroNavarroTejero2018}
Alberto Navarro, Jos{\'e} Navarro, and Carlos {Tejero Prieto}.
\newblock Natural operations on holomorphic forms.
\newblock \emph{Archivum Mathematicum}, 54\penalty0 (4):\penalty0 239--254,
  2018.
\newblock \doi{10.5817/AM2018-4-239}.
\newblock URL \url{https://www.dml.cz/manakin/handle/10338.dmlcz/147500}.
\newblock Original source: arXiv:1610.04559v1 (2016).

\bibitem[Palais and Terng(1977)]{PalaisTerng1977}
Richard~S. Palais and Chuu-Lian Terng.
\newblock Natural bundles have finite order.
\newblock \emph{Topology}, 16\penalty0 (3):\penalty0 271--277, 1977.
\newblock \doi{10.1016/0040-9383(77)90008-8}.

\bibitem[{The Stacks Project Authors}(2026)]{Stacks}
{The Stacks Project Authors}.
\newblock {The Stacks Project}, 2026.
\newblock URL \url{https://stacks.math.columbia.edu}.

\end{thebibliography}
\end{document}